\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,graphicx}
\usepackage[margin=1in,headheight=15pt]{geometry}
\definecolor{blueink}{HTML}{154C61}
\usepackage[colorlinks=true,allcolors=blueink]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem*{remark}{Remark}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\abs}[1]{\lvert #1\rvert}\newcommand{\R}{\mathbb R}
\newcommand{\U}{\widehat U}
\title{\color{blueink}\bfseries Geodesics and shortest paths are not unique\\ near a conifold point}
\author{Christopher D. Long}
\date{27 December 2026}
\hypersetup{pdftitle={Geodesics and shortest paths are not unique near a conifold point},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Raman and Vafa conjecture that two points of a marked moduli space are joined by at most one geodesic and by exactly one shortest path, where paths may pass through singular points at finite distance. Both statements fail for the marked vector multiplet space of type IIB string theory on the mirror quintic with the conifold point included. We prove a local theorem for logarithmic metrics that also applies to the Weil--Petersson metric of one-parameter conifold degenerations under explicit period hypotheses. For two points at coordinate radius $\rho$, two smooth geodesics have the same lifted endpoints throughout an angular interval just above $\pi$ of width asymptotic to $\pi/(2\log(1/\rho))$. At a transition angle $\pi+\pi/(2L)+O((\log L)/L^2)$, where $L=\log(1/\rho)+b(0)$ and $b$ is the bounded metric remainder, a smooth geodesic and a path through the conifold point are both shortest. The same argument gives unstable Weil--Petersson geodesics, contrary to a sub-conjecture of Cecotti. The contractibility conjecture is unaffected.
\end{abstract}

\section{Statement}

The marked moduli space $\widehat{\mathcal M}$ of a gravitational theory parametrizes the theory together with a basis of its observables. Conjecture~2 of Raman and Vafa \cite{rv} asserts, for the physical metric, that
\begin{enumerate}
\item[(i)] there is at most one geodesic between any two points of $\widehat{\mathcal M}$, and
\item[(ii)] there is exactly one shortest path between any two points, and it is piecewise geodesic, possibly passing through singular points at finite distance.
\end{enumerate}
Their main interior test is the conifold point of the mirror quintic \cite[\S6.1]{rv}. We show that it is a counterexample to both parts.

Let $U^*=\{0<\abs z<r_*\}$ with $r_*\le1$, carrying a smooth metric
\begin{equation}\label{metric}
 g=a^2\Bigl(\log\tfrac1{\abs z}+b(z)\Bigr)\abs{dz}^2,\qquad a>0,\qquad \abs{b}\le B,\quad \abs{\nabla b}\le B\log\tfrac{e}{\abs z}.
\end{equation}
The gradient bound shows that $b$ extends continuously to $0$. Let $\U$ be the universal cover of $U^*$, with $\theta=\arg z\in\R$, completed at the inner end in its intrinsic length metric. This adds a single point $0$, the \emph{tip}. Indeed, radial lengths from radius $u$ to $0$ are $O(u\sqrt{\log(e/u)})$ uniformly in the angle. For any two lifts, one can join the inward radii by an arc at arbitrarily small radius whose length tends to zero for the given angular difference. Thus the diameter of $\{0<\abs z\le u\}$ tends to zero, even on the infinite cover. We call a smooth solution of the geodesic equation on the regular locus a geodesic, without requiring it to minimize globally.

\begin{theorem}\label{main}
Let $X$ be a length space containing $\U$ as an open neighborhood of the tip with the above intrinsic lengths of curves. There are $C$ and $\rho_0>0$ such that the following holds for $0<\rho<\rho_0$. Put $L=\log(1/\rho)+b(0)$, $p=(\rho,0)$ and $q_\theta=(\rho,\theta)$ in $\U$.
\begin{enumerate}
\item[(a)] For every $\theta$ with $\pi+C\rho<\theta<\pi+\dfrac{\pi}{2L}-C\dfrac{\log L}{L^2}$ there are at least two geodesics from $p$ to $q_\theta$ in $\U\setminus\{0\}$, with different initial directions. Both stay in $\abs z\le\rho$.
\item[(b)] There is a $\theta_1$ with $\pi+\dfrac{\pi}{2L}-C\dfrac{\log L}{L^2}<\theta_1\le\pi+\dfrac{\pi}{2L}+\dfrac{C}{L^2}$ such that $p$ and $q_{\theta_1}$ are joined by two shortest paths in $X$, one a geodesic avoiding the tip and the other passing through it.
\end{enumerate}
\end{theorem}

In (a) the total changes of angle agree in $\R$, so the two geodesics are homotopic relative to their endpoints in the punctured disc. No finer covering separates their endpoints.

\begin{proposition}\label{wp}
Let a one-parameter family of Calabi--Yau threefolds over $U^*$ have Picard--Lefschetz monodromy $T v=v+\varepsilon\langle v,\delta\rangle\delta$ with $\varepsilon\neq0$ and $\delta\ne0$. Choose a frame $\Omega$ of the Hodge line in its canonical extension, so the untwisted period vector is holomorphic at $0$. Suppose the period $t=\langle\Omega,\delta\rangle$ has a simple zero at $z=0$ and $e^{-K}=i\langle\Omega,\overline\Omega\rangle$ has a positive limit there. Then the Weil--Petersson metric has the form \eqref{metric} near $0$.
\end{proposition}

\begin{corollary}\label{quintic}
Both parts of Conjecture~2 of \cite{rv} fail for the marked vector multiplet moduli space of type IIB string theory on the mirror quintic, with the tip included as in \cite[\S6.1, Fig.~4]{rv}.
\end{corollary}

\begin{proof}
The complex structure moduli metric is exact in type IIB. In the coordinate $y=1-\psi^{-5}$ the Picard--Fuchs equation has exponents $0,1,1,2$ at the conifold point $y=0$. The coefficient of $\log y$ is a solution $t=y+\tfrac7{10}y^2+\cdots$, a multiple of the period of the vanishing three-sphere, and $e^{-K}$ has a positive limit \cite{cdgp}. Proposition~\ref{wp} applies. The monodromy $T$ has infinite order and acts faithfully on the charges. Hence the part of the marked moduli space over a small punctured disc around the conifold point is a union of copies of the universal cover, as in \cite[\S6.1]{rv}, with one singular point adjoined to each. Theorem~\ref{main} applies.
\end{proof}

In a regular $\mathcal N=2$ product chart, holding the hypermultiplet coordinate fixed preserves the geodesic equation. Corollary~\ref{quintic} asserts global minimality of the two paths only in the vector factor. In a global metric product the tie extends to the full space, since projection to the vector factor cannot increase length. It also suffices to have a product neighborhood extending over the completed tip with a uniform positive cost of leaving it. Indeed, both competing lengths tend to zero, so a shorter path would have to stay in that neighborhood, where the same projection argument applies. We do not establish either product hypothesis for the full space.

\begin{corollary}\label{stable}
In the setting of Theorem~\ref{main} there are geodesics in $\U\setminus\{0\}$ with interior conjugate points. In particular some Weil--Petersson geodesics on the moduli space of the mirror quintic are unstable.
\end{corollary}

This contradicts the sub-conjecture in \cite[Remark~1]{cec} that every Weil--Petersson geodesic on the moduli space of a Calabi--Yau threefold is stable.

\paragraph{Where the earlier tests stop.} Raman and Vafa study Jacobi fields along a geodesic that runs into the conifold point, and show that they have no zero before the point is reached. The conjugate points found here lie on geodesics that pass close to the point, after the passage. They also observe, using \cite{bkhw}, that geodesics from $\psi=0$ meet the real axis again only beyond $\psi=1$, hence on different sheets. Our two arcs start near the tip and have identical lifted endpoints. For positive sweep and fixed small $\rho$, geodesics approaching the tip have limiting sweeps within $O(\rho)$ of $\pi$. The maximum exceeds $\pi$ by order $1/L$. This separation gives the second geodesic.

\section{Geodesics as turning proportional to sweep}

Put $\eta=1/L$ and $z=\rho w$. Dividing \eqref{metric} by the constant $a^2\rho^2L$ gives
\begin{equation}\label{scaled}
 \Lambda\abs{dw}^2,\qquad \Lambda=1+\eta(\ell+e),\quad \ell=\log\tfrac1{\abs w},\quad e(w)=b(\rho w)-b(0).
\end{equation}
Here $\rho=e^{b(0)-1/\eta}$ is smaller than every power of $\eta$. We work in $\abs w\le4$, with $\rho$ small, and $C$ denotes constants depending only on $B$. Since $\Lambda=\eta(\log\frac1{\rho\abs w}+b(\rho w))$, we have $\eta\log\frac e{\rho\abs w}\le2\Lambda$. The bounds on $b$ give
\begin{equation}\label{errors}
 \eta\abs{\nabla e}\le C\rho\Lambda,\qquad \Lambda=(1+\eta\ell)(1+O(\rho)).
\end{equation}
Let $w(s)$ be a geodesic parametrized by Euclidean arclength, with unit tangent $T=e^{i\varphi}$ and normal $N=iT$, and let $n=\sqrt\Lambda$. The geodesic equation is $(nT)'=\nabla n$. Write $u\times v=\operatorname{Im}(\bar uv)$, $r=\abs w$ and $\theta'=(w\times T)/r^2$. Define
\[
 h=\frac{\eta}{2\Lambda},\qquad J=n\,(w\times T)=n r^2\theta'.
\]

\begin{lemma}\label{eqs}
Along a geodesic in $\abs w\le4$,
\begin{align}
 \varphi'&=h\,\theta'+O(\rho),\label{turn}\\
 \abs{J'}&\le C\rho\, r\sqrt\Lambda,\label{ang}\\
 (r^2)''&\ge1.\label{convex}
\end{align}
\end{lemma}
\begin{proof}
The normal part of the geodesic equation is $\varphi'=N\cdot\nabla\log n=\frac{\eta}{2\Lambda}N\cdot\nabla(\ell+e)$. Since $N\cdot\nabla\ell=-(w\cdot N)/r^2=(w\times T)/r^2=\theta'$, \eqref{turn} follows from \eqref{errors}. Next, $J'=T\times nT+w\times\nabla n=\partial_\theta n=\eta\,\partial_\theta e/(2\sqrt\Lambda)$, which gives \eqref{ang}. Finally $(r^2)''=2+2\varphi'(w\cdot N)=2-2\varphi'r^2\theta'$. As $r\abs{\theta'}\le1$ and $h\le\eta$, this is at least $2-2\eta-C\rho\ge1$.
\end{proof}

Follow a geodesic from $w=1$ into the unit disc until it next reaches the circle or hits the tip. By \eqref{convex} this takes bounded Euclidean arclength, since $r(s)^2\ge1-2s+s^2/2$. Away from the tip the equation continues smoothly, and if $r\to0$ then $J\to0$ by $\abs J\le rn$. For an arc avoiding the tip, $r$ attains its minimum at a unique $s_0$, the exit is transverse and $r(s)^2\ge(s-s_0)^2/2$. Its Euclidean length is at most $2\sqrt2$, and $\abs{J(s_0)}=r(s_0)n(s_0)>0$. Let $\alpha\in(-\frac\pi2,\frac\pi2)$ be the starting angle measured from the inward radius, so that $T(0)=e^{i(\pi-\alpha)}$. Let $\Theta$ be the total change of $\theta$ until the exit, and let $\alpha'$ be the angle from the outward radius to the tangent at the exit.

\begin{lemma}\label{sweep}
If $J(s_0)>0$, then
\begin{equation}\label{key}
 \Theta=\pi-\alpha-\alpha'+\int h\,d\theta+O(\rho),\qquad \alpha,\alpha'\ge-C\rho .
\end{equation}
The error is uniform in $\alpha$. Also $\Theta\le\pi+\frac{\pi\eta}2+C\eta^2$. If instead $J(s_0)<0$, then $\Theta\le C\rho$.
\end{lemma}
\begin{proof}
First assume $J(s_0)>0$. The angle $\varphi-\theta$ from the radius to the tangent starts at $\pi-\alpha$. It lies in $(\frac\pi2,\frac{3\pi}2)$ while $r$ decreases, equals $\frac\pi2$ at $s_0$ because $J(s_0)>0$, and then lies in $(-\frac\pi2,\frac\pi2)$. It therefore ends at $\alpha'$ with no multiple of $2\pi$ added. The change of $\varphi$ is thus $\Theta+\alpha+\alpha'-\pi$, and \eqref{turn} gives the formula. By \eqref{ang}, $J$ changes by $O(\rho)$ over the whole path. Since $J(s_0)>0$ and $n=1+O(\rho)$ on $r=1$, both $\sin\alpha$ and $\sin\alpha'$ are at least $-C\rho$.

For either sign of $J(s_0)$, put $f(r)=r\sqrt{1+\eta\log(1/r)}$. Its square has derivative $r(2+2\eta\log(1/r)-\eta)>0$ for $0<r\le1$. At any $u$ between $s_0$ and $s$, convexity gives $r(u)\le r(s)$, hence \eqref{errors} gives $r(u)n(u)\le C f(r(s))\le C r(s)n(s)$. Integrate \eqref{ang} over this interval of length at most $\sqrt2\,r(s)$ to get
\begin{equation}\label{jbound}
 \abs{J(s)-J(s_0)}\le C\rho\,r^2\sqrt\Lambda,\qquad\text{so}\qquad \Bigl|\theta'-\frac{J(s_0)}{r^2\sqrt\Lambda}\Bigr|\le C\rho .
\end{equation}
For $J(s_0)<0$ this bounds the positive variation $\int\max(\theta',0)\,ds$ by $C\rho$, giving the last assertion. For $J(s_0)>0$ it bounds the negative variation by $C\rho$, so $\int\abs{\theta'}\,ds\le\Theta+C\rho$. In the unit disc $h\le\frac\eta2+C\rho$ by \eqref{errors}. Thus \eqref{key} gives $\Theta(1-\frac\eta2-C\rho)\le\pi+C\rho$.
\end{proof}

\begin{lemma}\label{limit}
Let $\gamma_j$ be geodesics from $w=1$ as above with $J(s_0)>0$ whose minimum coordinate radii $r_j$ tend to $0$. Then $\limsup\abs{\Theta(\gamma_j)-\pi}\le C\rho$.
\end{lemma}
\begin{proof}
We have $J(s_0)=r_j\sqrt{\Lambda(s_0)}\to0$. By \eqref{ang} the angles $\alpha,\alpha'$ have $\limsup\abs\alpha,\limsup\abs{\alpha'}\le C\rho$. Fix $\kappa\in(0,1)$. On $r\ge\kappa$, \eqref{jbound} gives $\abs{\theta'}\le C\kappa^{-2}J(s_0)+C\rho$. On $r<\kappa$ use the total variation bound from Lemma~\ref{sweep}. Together these give
\[
 \int_{\gamma_j}h\,\abs{d\theta}\le C\kappa^{-2}J(s_0)+C\rho+C\sup_{r<\kappa}h.
\]
Take the upper limit as $j\to\infty$ with $\kappa$ fixed, then let $\kappa\downarrow0$. Since $h$ tends uniformly to zero at the tip, \eqref{key} now gives the claim.
\end{proof}

This is the point of the argument. The turning rate $h=1/(2\log(1/\abs z)+2b)$ tends to zero at the conifold point, but so slowly that a geodesic missing it by a scaled distance of order $\eta^2$ still turns by nearly $\pi\eta/2$.

\section{Two geodesics}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(a)}]
For $\alpha\in[-\eta^2,\pi\eta]$ consider the geodesic $\gamma_\alpha$ from $w=1$. Since $J(0)=(1+O(\rho))\sin\alpha$ and $\abs{J(s)-J(0)}\le C\rho$ by \eqref{ang}, there is $K$ depending only on $B$ such that $\abs J\ge\rho$ with the sign of $\alpha$ throughout whenever $\abs\alpha\ge K\rho$. These arcs cannot reach the tip. Let $\alpha_0$ be the supremum of the $\alpha\in[-\eta^2,\eta^2]$ for which $\gamma_\alpha$ reaches the tip or has $J(s_0)<0$. Then $\abs{\alpha_0}\le K\rho$. The set of $\alpha$ for which $\gamma_\alpha$ avoids the tip is open, and the sign of $J(s_0)$ is locally constant on it. Hence $\gamma_{\alpha_0}$ reaches the tip. For $\alpha_0<\alpha\le\pi\eta$ the geodesic avoids the tip with $J(s_0)>0$, and $\Theta(\alpha)$ is a smooth function because the exit is transversal.

\emph{Near $\alpha_0$.} For every $\kappa>0$ the limiting arc reaches $r<\kappa$ before hitting the tip. By continuous dependence up to that regular point, the minimum radius tends to zero as $\alpha\downarrow\alpha_0$. Lemma~\ref{limit} gives $\limsup\Theta(\alpha)\le\pi+C\rho$.

\emph{At $\alpha=\eta^2$.} Here $J=\eta^2+O(\eta^3)$ throughout and $\alpha'=\eta^2+O(\eta^3)$. At $r\le\eta^3$ we would have $\abs J\le rn\le C f(\eta^3)=O(\eta^3)$ by the comparison in Lemma~\ref{sweep}. Thus $r>\eta^3$ along the path. Hence $h=\frac\eta2+O(\eta^2\log\frac1\eta)$ there, and \eqref{key} gives
\[
 \Theta(\eta^2)=\pi+\frac{\pi\eta}2+O\bigl(\eta^2\log\tfrac1\eta\bigr).
\]

\emph{At $\alpha=\pi\eta$.} Now $\alpha'=\pi\eta+O(\rho)$ and $0\le\int h\,d\theta\le\frac{\pi\eta}2+C\eta^2$. Thus $\Theta(\pi\eta)\le\pi-\frac{3\pi\eta}2+C\eta^2<\pi$.

By the intermediate value theorem every value in $(\pi+C\rho,\ \pi+\frac{\pi\eta}2-C\eta^2\log\frac1\eta)$ is taken by $\Theta$ on $(\alpha_0,\eta^2)$ and again on $(\eta^2,\pi\eta)$. The two geodesics start at $p$ in different directions and end at the same point $q_\theta$ of $\U$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{stable}]
By the three estimates $\Theta$ has an interior maximum at some $\alpha_*\in(\alpha_0,\pi\eta)$. Parametrize the nearby geodesics by arclength $t$ of \eqref{scaled}, continuing them slightly past the transverse exit at time $\tau(\alpha)$. The fixed-$t$ variation $Y=\partial_\alpha\gamma_\alpha|_{\alpha_*}$ is a Jacobi field. Changing from Euclidean to metric arclength changes the variation only by a tangent term. The lifted exit point is stationary at $\alpha_*$, so for $\gamma=\gamma_{\alpha_*}$ and $\tau_*=\tau(\alpha_*)$ we have
\[
  Y(\tau_*)+\tau'(\alpha_*)\dot\gamma(\tau_*)=0.
\]
The normal projection of $Y$ is again a Jacobi field, since $\dot\gamma$ is parallel and the curvature term is normal. It vanishes at both ends and has nonzero initial derivative because the initial direction varies. Thus the exit is conjugate to $p$. Extending a little beyond the exit gives a negative direction for the second variation by the Jacobi condition.
\end{proof}

\section{Two shortest paths}

Let $d$ be distance in $X$ in the scaled units of \eqref{scaled}, and put $D(\theta)=d(p,0)+d(0,q_\theta)$. Both $d(p,q_\theta)$ and $D(\theta)$ are continuous in $\theta$. A radial segment to the tip from radius $u\le1$ has length at most
\[
 R(u)=(1+C\rho)\int_0^u\sqrt{1+\eta\log(1/r)}\,dr.
\]
Thus $R(u)\to0$ as $u\to0$ uniformly in the lift, and $D(\theta)\le2R(1)\le2+C\eta$. Since $\U$ is open at the tip, leaving it from either endpoint costs a fixed positive length in the original units for small $\rho$. This cost diverges after division by $a\rho\sqrt L$. Within $\U$, going from $r=1$ to $r=4$ alone costs at least $3(1-C\eta)$ by \eqref{errors}. Consequently minimizing sequences between the endpoints or from either endpoint to the tip eventually stay in $r<4$.

\begin{lemma}\label{exist}
There is a shortest path from $p$ to $q_\theta$. One that avoids the tip is a geodesic contained in $\abs w\le1$. One that meets the tip has length $D(\theta)$.
\end{lemma}
\begin{proof}
First take $x=p$ or $q_\theta$ and $d_0=d(x,0)$. Parametrize a minimizing sequence from $x$ to $0$ at constant speed $l_j\to d_0$ on $[0,1]$. At time $t\le1-\delta$ its distance to the tip is at least $d_0-tl_j\ge\delta d_0/2$ for all sufficiently large $j$. The bound $R$ therefore keeps the radii on this interval above a fixed $\kappa>0$. Since $n\ge1-C\eta$ and length dominates $\int nr\,\abs{d\theta}$, the lifted angles remain bounded too. This gives a compact rectangle in the cover. Arzel\`a--Ascoli and a diagonal subsequence yield a $d_0$-Lipschitz limit on $[0,1)$. Its distance to $0$ is at most $(1-t)d_0$ by the remaining length bound, so it extends to a shortest path on $[0,1]$.

If $d(p,q_\theta)=D(\theta)$, concatenate these two minimizing arcs through the tip. In the strict inequality case, every path of length $l$ from $p$ to $q_\theta$ satisfies
\begin{equation}\label{gap}
 D(\theta)\le l+2d(y,0)\qquad\text{at each point $y$ of the path}.
\end{equation}
Thus a minimizing sequence stays uniformly away from the tip. The compact rectangle argument now applies on all of $[0,1]$, and lower semicontinuity of length gives a minimizer. Any minimizer avoiding the tip is a smooth geodesic and lies in $r\le1$ by \eqref{convex}. Any minimizer through the tip has length $D(\theta)$ by additivity.
\end{proof}

\begin{lemma}\label{bypass}
For some constant $K$, if $0\le\theta\le\pi+\pi\eta/2-K\eta^2\log(1/\eta)$ then $d(p,q_\theta)<D(\theta)$.
\end{lemma}
\begin{proof}
Set $s=\eta^2$, $\delta=(\theta-\pi)_+$ and $F(u)=\sqrt{1+\eta u}$. Each path from the unit circle to the tip crosses every intermediate radius. Thus with $\lambda(x)=\log(1/x)$ and $I=\int_0^1 F(\lambda(x))\,dx=1+O(\eta)$ we have $D(\theta)\ge 2I-O(\rho)$ by \eqref{errors}.

Join $1$ to $se^{i\theta/2}$ and then to $e^{i\theta}$ by straight segments. Each sweeps less than $\pi$, so the lift has the required endpoint. Each Euclidean length is at most $1+(s^2+s\delta)/2$. Parametrize the first by $w=x+(1-x)se^{i\theta/2}$, $0\le x\le1$. For $A=x^2+(1-x)^2s^2$ and $m=-\tfrac12\log A$,
\[
 |w|^2\ge A-\delta sx(1-x),\qquad
 \log(1/|w|)\le m+C\delta sx(1-x)/A .
\]
The second inequality follows since $sx(1-x)/A\le1/2$. The integral of this ratio is $O(s\log(1/s))$ by splitting at $x=s$. As $F'\le\eta/2$ on the nonnegative axis, the extra integrated cost is $O(\eta\delta s\log(1/s))$.

For the saving, $0\le m\le\lambda$, and integration by parts after $t=(1-x)/x$ gives
\[
 \int_0^1(\lambda-m)\,dx
 =\int_0^\infty\frac{s^2t}{(1+t)(1+s^2t^2)}\,dt
 =\frac{\pi s/2+s^2\log s}{1+s^2}.
\]
Moreover $2(\lambda-m)\le\log(1+s^2/x^2)$, so
$\int_0^1\lambda(\lambda-m)\,dx=O(s\log(1/s))$ by $x=su$, since $(1+|\log u|)\log(1+u^{-2})$ is integrable. Using $F'(u)\ge\eta/2-\eta^2 u/4$ yields
\[
 \int_0^1(F(\lambda)-F(m))\,dx
 \ge \pi\eta s/4-O(\eta s^2\log(1/s)+\eta^2s\log(1/s)).
\]
The reflected segment has the same radial estimates. Subtract the radial lower bound before estimating the error. Since $\delta=O(\eta)$, \eqref{errors} gives
\[
 d(p,q_\theta)-D(\theta)
 \le s\bigl(\delta-\pi\eta/2+O(\eta^2\log(1/\eta))\bigr)+O(\rho).
\]
Taking $K$ sufficiently large proves the strict inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(b)}]
Let $S$ be the set of $\theta\in[1,2\pi]$ for which some shortest path from $p$ to $q_\theta$ avoids the tip, and let $V$ be the set for which some shortest path meets it. By Lemma~\ref{exist}, $S\cup V=[1,2\pi]$. The set $V=\{d(p,q_\theta)=D(\theta)\}$ is closed.

\emph{$S$ is closed.} Let $\theta_j\in S$ tend to $\theta$, with shortest geodesics $\gamma_j$ avoiding the tip. If their minimum radii have a positive lower bound on a subsequence, the compact rectangle argument of Lemma~\ref{exist} gives a further subsequence converging to a shortest path avoiding the tip. Otherwise the minimum radii $r_j$ tend to zero. Strict convexity of $r^2$ puts each arc strictly inside the unit disc between its endpoints. Its sweep is $\theta_j\ge1$, so Lemma~\ref{sweep} excludes $J(s_0)<0$ for small $\rho$. Lemma~\ref{limit} gives $\abs{\theta-\pi}\le C\rho$. At a point of minimum radius, \eqref{gap} gives
\[
 0\le D(\theta_j)-d(p,q_{\theta_j})\le2R(r_j)\longrightarrow0 .
\]
Continuity implies $d(p,q_\theta)=D(\theta)$, contradicting Lemma~\ref{bypass} since $C\rho=o(\eta)$.

Lemma~\ref{bypass} gives $1\notin V$, so $1\in S$. By Lemma~\ref{sweep} no geodesic that avoids the tip and stays in the unit disc has sweep $2\pi$, so $2\pi\notin S$ and $2\pi\in V$. As $[1,2\pi]$ is connected, there is a $\theta_1\in S\cap V$. Then the lower bound follows from Lemma~\ref{bypass}, and the upper bound is Lemma~\ref{sweep}.
\end{proof}

\section{The Weil--Petersson metric}

\begin{proof}[Proof of Proposition~\ref{wp}]
Since $(T-I)^2=0$, the untwisted section $A=\Omega-\frac{\varepsilon t\log z}{2\pi i}\delta$ is single-valued and, by the choice of frame, holomorphic at $0$. Also $\langle A,\delta\rangle=t$ since $\langle\delta,\delta\rangle=0$. Expanding,
\[
 E:=e^{-K}=i\langle\Omega,\overline\Omega\rangle=E_0+\kappa\abs t^2\log\abs z,\qquad E_0=i\langle A,\overline A\rangle,\quad \kappa=-\frac{\varepsilon}{\pi},
\]
with $E_0$ real analytic and $E(0)=E_0(0)>0$. Write $t'=dt/dz$. The metric coefficient is
\[
 \partial_z\partial_{\bar z}K=-\frac{\partial_z\partial_{\bar z}E}{E}+\frac{\abs{\partial_zE}^2}{E^2}.
\]
Here $\partial_z\partial_{\bar z}(\abs t^2\log\abs z)=\abs{t'}^2\log\abs z+\operatorname{Re}(t\,\overline{t'}/z)$, and $t/z$ is holomorphic. Likewise $\partial_zE$ is $\kappa t'\bar t\log\abs z$ plus a function with bounded first derivatives. The coefficient is therefore $a^2(\log\frac1{\abs z}+b)$ with $a^2=\kappa\abs{t'(0)}^2/E(0)$. Since $\abs t^2\log\abs z$ has bounded first derivatives, so does $1/E$. Thus $b$ is a sum of a function with bounded first derivatives and terms $c(z)\log\abs z$, where $c$ has bounded first derivatives and $c(0)=0$. This gives the bounds in \eqref{metric}. Since $\kappa t'(0)\ne0$ and the metric is positive, $\kappa>0$ and $a>0$.
\end{proof}

At an ordinary double point the hypothesis $E(0)>0$ also follows from the limiting mixed Hodge structure: $F^3_{\lim}$ is a line of type $(3,0)$ in the polarized piece of weight three.

\section{The mirror quintic in numbers}

\begin{figure}[t]
\centering\includegraphics[width=\textwidth]{conifold-geodesics-figure.pdf}
\caption{Geodesics in the Weil--Petersson metric of the mirror quintic, starting at $y=1-\psi^{-5}=0.01$. Left: sweep minus $\pi$ until $\abs y=0.01$ again. Right: two geodesics with the same end points on the infinite cover, at sweep $\pi+0.1$. Numerical integration.}
\label{fig}
\end{figure}

The accompanying program \texttt{verify\_g10.py} computes the metric from hypergeometric series. Numerically, the invariant Hermitian forms for the monodromies at $\psi=\infty$ and $\psi=1$ span a line. In the normalization $E(0)=1$ the program gives $a^2=0.0025153$ and $b(0)=2.5384$ in the coordinate $y$. At $\abs y=0.01$ the computed maximum sweep is $\pi+0.12771$. For $\theta=\pi+0.1$ the two geodesics start at angles $7.682\cdot10^{-5}$ and $3.0107\cdot10^{-2}$ from the inward radius. Their lengths are $0.0028576654$ and $0.0028569487$ (Figure~\ref{fig}). At $\theta\simeq\pi+0.12478$ the computed lengths of a smooth arc and a path through the tip agree to the displayed precision at $0.0028576844$. This comparison illustrates the transition. It does not certify global minimality at this particular radius. The proof uses no floating-point estimates.

\begin{remark}
Theorem~\ref{main} concerns points at finite distance in the interior and has no bearing on the contractibility of $\widehat{\mathcal M}$ (Conjecture~1 of \cite{rv}). The companion note \cite{inf} studies the separate asymptotic conjecture (Conjecture~2$'$).
\end{remark}

\paragraph{Prior work.} Attraction of geodesics toward the conifold point of the mirror quintic was seen numerically in \cite{bkhw}. Ruehle and Sung \cite{rs} give a heuristic argument for uniqueness from attractor flows and state that it is not a proof. Cecotti \cite{cec} integrates the geodesics of the leading logarithmic metric. A targeted search on 27 December 2026 found no earlier counterexample. It was not exhaustive.

\paragraph{Provenance.} Claude (Anthropic) selected the problem, developed the original argument, program and draft, and searched the literature. ChatGPT (OpenAI) independently reviewed Lemmas~\ref{sweep}, \ref{limit} and~\ref{bypass} in \href{https://github.com/long-mathematics/swampland-conjectures/issues/30}{issue~\#30} and reran the numerical checks. This version combines Claude's \href{https://github.com/long-mathematics/swampland-conjectures/pull/42}{parallel revision} of the product and Jacobi arguments with ChatGPT's expanded proofs and qualifications on the metric completion. No independent human verification is claimed.

ChatGPT (OpenAI) checked the references and revised the estimates for this version.

\end{document}